\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\gcon}{\gamma_{\mathrm c}}
\newcommand{\maxleaf}{L_{\max}}
\title{Counterexamples to Linial's spanning tree conjecture\\at minimum degree eight}
\author{YuWen LI}
\date{Preprint --- 26 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For every integer $k\ge2$ we construct connected graphs of minimum degree eight on $40k$ vertices
whose maximum number of leaves in a spanning tree is exactly $26k+2$.
A second construction gives $8$-regular graphs on $35k$ vertices with
exactly $23k+2$ leaves in an optimal spanning tree. For any fixed additive constant,
both families violate Linial's proposed bound for all sufficiently large $k$.
\end{abstract}

\section{The bound and the constructions}

All graphs are finite, simple and undirected. Write $\maxleaf(G)$ for the
maximum number of leaves in a spanning tree of a connected graph $G$.
Linial's conjecture, as recorded by Kleitman and West
\cite[p.~99]{KW}, asks, for each integer $\delta\ge 3$, for a constant
$c_\delta$ such that every
connected graph $G$ of order $n$ and minimum degree at least $\delta$
satisfies
\[
  \maxleaf(G)\ge \frac{\delta-2}{\delta+1}n+c_\delta.
\]
Luong \cite{Luong} gives counterexamples for every $\delta\ge9$.
We adapt the use of blocks linked through designated vertices and
rooted attachments from \cite[Sections 2, 4 and 5, and Remark 8]{Luong}.
Each of our blocks contains two roots that must both reach the rest
of the graph through a small central subgraph.

A \emph{connected dominating set} is a nonempty vertex set $C$ inducing
a connected subgraph such that each vertex outside $C$ has a neighbor
in $C$. Write $\gcon(G)$ for its minimum size. For $n\ge3$,
\begin{equation}\label{eq:leaves}
  \maxleaf(G)=n-\gcon(G).
\end{equation}
Indeed, the nonleaves of any spanning tree form a connected dominating
set. Conversely, take a spanning tree of $G[C]$ for a minimum such set
and attach every remaining vertex by one edge to $C$. This gives at
least $n-|C|$ leaves, and the first direction makes this count exact.

\begin{theorem}\label{thm:main}
For each integer $k\ge2$ there are connected graphs $A_k$ and $B_k$
with the following parameters.
\[
\begin{array}{c|c|c|c|c}
G & |V(G)| & \text{vertex degrees} & \gcon(G) & \maxleaf(G)\\ \hline
A_k &40k&8,9&14k-2&26k+2\\
B_k &35k&8&12k-2&23k+2
\end{array}
\]
\end{theorem}

\section{Two rooted graphs}

For a rooted graph $H$ with root $r$, let $\gcon(H,r)$ denote the minimum
size of a connected dominating set containing $r$. In $H_j$ for
$j\in\{5,4\}$, the root is adjacent exactly to a clique
$S=\{s_1,\ldots,s_j\}$. Write $D$ for the remaining vertices.
We specify all edges involving $D$ below.

\paragraph{The graph $H_5$.}
For each two-element subset $P$ of $\{1,\ldots,5\}$ take one vertex
$d_P$ in $D$. Join $d_P$ to $s_i$ precisely when $i\in P$, and join
distinct $d_P,d_Q$ precisely when $P\cap Q\ne\varnothing$.
The order is $1+5+10=16$. Each $s_i$ has degree $1+4+4=9$,
each $d_P$ has degree $2+6=8$, and the root has degree five.

\paragraph{The graph $H_4$.}
Use the four partitions of $\{1,2,3,4\}$ listed with multiplicity below,
where $ij$ denotes $\{i,j\}$.
\[
  12\mid34,\qquad 13\mid24,\qquad 14\mid23,\qquad 12\mid34.
\]
For each occurrence create a separate pair of vertices in $D$, one
for each part. Join each vertex to the two $s_i$ indexed by its part.
Inside $D$ take the complete graph on eight vertices with the four
designated pair edges deleted. The order is $1+4+8=13$.
Each $s_i$ has degree $1+3+4=8$, each vertex of $D$ has degree
$2+6=8$, and the root has degree four.

\begin{lemma}\label{lem:root}
We have $\gcon(H_5,r)=5$ and $\gcon(H_4,r)=4$.
\end{lemma}
\begin{proof}
In $H_5$ give $r$ the empty label set, $s_i$ the singleton $\{i\}$,
and $d_P$ the label set $P$. Order any connected dominating set
containing $r$ by growing a tree from $r$, so that every later vertex
has an earlier neighbor. Each added vertex introduces at most one
new label. In particular, an added $d_P$ shares a label with its
earlier neighbor. If two labels were absent, the vertex indexed by
that pair would lie outside the set and have no neighbor in it.
At least four labels are therefore required. The root and any four
vertices of $S$ suffice.

In $H_4$ any connected dominating set containing $r$ meets $S$.
If it had size at most three, we could enlarge it to size three while
preserving connectivity and domination. If the two other vertices
are $s_i,s_j$, a vertex of $D$ labeled by the complementary pair is
undominated. If they are $s_i$ and $d\in D$, connectivity requires
$s_i$ to be adjacent to $d$. Then the designated mate of $d$ is
undominated. Finally, $r$ and any three vertices of $S$ suffice.
\end{proof}

\section{Cyclic assembly and exact counts}

In both constructions a block has two vertices $u,v$ called portals,
two triples $X=\{x_1,x_2,x_3\}$ and $Y=\{y_1,y_2,y_3\}$, and two
disjoint rooted graphs with roots called $a$ and $b$. All these
vertex sets are disjoint. The portals are adjacent to each other
and to every vertex in $X\cup Y$. In a ring of $k$ copies of the
block, add the edge from $v$ in copy $i$ to $u$ in copy $i+1$ for
each $i$, with indices modulo $k$. These are the only edges between
blocks. For $k=2$ the two interblock edges join the same two blocks
but use four distinct endpoints. The remaining edges of each block are as follows.

\paragraph{Construction of $A_k$.}
Use two copies of $H_5$. Make $X\cup Y$ a clique and join $a$ to
every vertex of $X$ and $b$ to every vertex of $Y$. The block has
$8+2\cdot16=40$ vertices. Each portal has degree $1+6+1=8$.
Each vertex in $X\cup Y$ has degree $5+2+1=8$, and each root has
degree $5+3=8$. All remaining degrees follow from $H_5$.

\paragraph{Construction of $B_k$.}
Use two copies of $H_4$ and add one vertex $z$. On $X\cup Y\cup\{z\}$
take the complete graph with edges $x_i y_i$ deleted for $1\le i\le3$.
Join $a$ to $X\cup\{z\}$ and $b$ to $Y\cup\{z\}$. The block has
$9+2\cdot13=35$ vertices. The portals still have degree eight.
Each vertex of $X\cup Y$ has degree $5+2+1=8$, the degree of $z$
is $6+2=8$, and both roots have degree $4+4=8$.
Thus $B_k$ is $8$-regular. Both constructions are connected and simple.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $C$ be a connected dominating set in either graph. Each attached
rooted graph contains a vertex of $C$ away from its root, since a
vertex of $D$ can only be dominated from inside that attachment
and is nonadjacent to its root.
The root is the only exit and $C$ also
meets every other attachment, so the root belongs to $C$.
The restriction of $C$ to the attachment is connected, since every
selected vertex in it has a path in $C$ to the root that stays in
the attachment. This restriction dominates the attachment as well.
Lemma~\ref{lem:root} therefore charges ten vertices per block in $A_k$
and eight in $B_k$ for the two attachments.

Every block meets $C$. Form a graph on the $k$ blocks, joining two
whenever an edge between them has both endpoints in $C$. This graph
is connected, since a path in $G[C]$ projects to a walk in it after
consecutive repetitions are suppressed. Thus at least $k-1$ interblock
edges have both endpoints in $C$. Their endpoints are pairwise distinct,
requiring at least $2k-2$ portals.

For each of the two roots, follow a path in $G[C]$ to another block.
Each path reaches a selected portal in the starting block before leaving.
In $A_k$ the path from $a$ must meet $X$ and the path from $b$ must meet $Y$.
In $B_k$ the only vertex outside the attachments adjacent to both
roots is $z$, which has no portal neighbor. Thus at least two vertices
of $X\cup Y\cup\{z\}$ are needed there as well. Adding the disjoint
contributions gives
\[
  \gcon(A_k)\ge 10k+2k+2k-2,\qquad
  \gcon(B_k)\ge 8k+2k+2k-2.
\]

For equality, select the endpoints of all but one interblock edge,
leaving a path through the blocks. At least one portal is selected in
each block, and two selected portals in the same block are adjacent.
In every attachment take the root and all but one vertex of $S$.
In each block of $A_k$ also take $x_1,y_1$, and in each block of $B_k$
take $x_1,z$. These choices connect both roots to the selected portals
and dominate the remaining block vertices. They attain both lower
bounds, and \eqref{eq:leaves} gives the asserted tree counts.
\end{proof}

In particular, the leading coefficients satisfy
\[
   \frac{26}{40}=\frac{13}{20}<\frac23,\qquad
   \frac{23}{35}<\frac23.
\]
The differences $\maxleaf(G)-2|V(G)|/3$ are $2-2k/3$ for $A_k$ and
$2-k/3$ for $B_k$. Both tend to $-\infty$, so no fixed $c_8$ can
make Linial's bound hold, even for $8$-regular graphs.

\paragraph{Formal verification.}
The accompanying Lean 4.19.0 development proves both exact leaf counts
using explicit adjacency tables. It also proves that, given any natural
numbers $D,N$, there exists a connected simple $8$-regular graph of order
$n\ge\max\{N,9\}$ in which every spanning tree has a leaf count $L$
satisfying $3L+D<2n$. Indeed, take $k=D+N+7$ in $B_k$, so
$2n-3\maxleaf(B_k)-D=N+1$. The formal statement uses natural numbers.
For any real $c_8$, a natural number $D\ge\max\{0,-3c_8\}$ then gives
$L<2n/3-D/3\le 2n/3+c_8$.

\paragraph{Contributions and disclosure.}
YuWen LI chose the degree-eight problem and requested
formal verification. AI systems (ChatGPT and Codex) produced the
constructions, arguments, manuscript, Lean development and checking
scripts under human direction. Independent human peer review is pending.


\begin{thebibliography}{9}
\bibitem{KW}
D.~J. Kleitman and D.~B. West,
Spanning trees with many leaves,
\emph{SIAM Journal on Discrete Mathematics} \textbf{4} (1991), 99--106.
\href{https://doi.org/10.1137/0404010}{doi:10.1137/0404010}.

\bibitem{Luong}
A. Luong,
Explicit counterexamples to Linial's conjecture for all $\delta\ge9$,
preprint, 2026.
\href{https://hexagonmath.org/pdf/2612.07341v2}{hexagon:2612.07341v2}.
\end{thebibliography}
\end{document}